\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm}
\usepackage[letterpaper,hmargin=1.07in,vmargin=0.93in]{geometry}
\usepackage[unicode,hidelinks]{hyperref}
\hypersetup{pdftitle={Parity quotients for two square-ice heights},pdfauthor={Yan Ru Pei}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Pp}{\mathbb P}
\newcommand{\Ee}{\mathbb E}
\newcommand{\Hom}{\mathcal H}
\newcommand{\bdy}{\partial\Omega}
\newcommand{\defect}[2]{\put(#1,#2){\circle*{4.2}}}
\newcommand{\squarepattern}[1]{%
  \begin{picture}(20,20)(-2,-2)
  \put(2.1,0){\line(1,0){11.8}}\put(2.1,16){\line(1,0){11.8}}%
  \put(0,2.1){\line(0,1){11.8}}\put(16,2.1){\line(0,1){11.8}}%
  \put(0,0){\circle{4.2}}\put(0,16){\circle{4.2}}%
  \put(16,0){\circle{4.2}}\put(16,16){\circle{4.2}}#1%
  \end{picture}}
\begin{document}
\begin{center}
  {\LARGE Parity quotients for two square-ice heights\par}
  \medskip
  {\large Yan Ru Pei\par}{\small Independent researcher, USA\par}
  \smallskip
  Version 2, December 9, 2026\par
  {\small \href{https://doi.org/10.5281/zenodo.25026618}{10.5281/zenodo.25026618}\par}
\end{center}

\begin{abstract}
For two independent square-ice heights with a common boundary, the parity of their half-difference specifies two planar bipartite quotients. At fixed parity, the half-sum and half-difference are independent uniform integer homomorphisms, and the absolute half-difference is positively associated. With checkerboard pins the parity weights factor into two counts of proper three-colourings. Under these pins, parity-changing bonds fail positive association precisely on rectangles containing a $4\times3$ vertex box, up to rotation. The site lattice FKG condition fails for parity and absolute half-difference in arbitrarily large boxes. The disagreement indicators at two central neighbours in the first free row have negative unconditioned covariance on each even square of side 4 through 18. We also give an obstruction to Markov resampling of the difference and a sign-resampling bound for boundary arms.
\end{abstract}

\section{A pair of quotient graphs}

Let $\Omega$ be a finite rectangle of the square lattice, with nearest-neighbour edges and perimeter $\bdy$. Write $p(x)=(x_1+x_2)\bmod 2$, with values in $\{0,1\}$. A square-ice height $h$ is an integer field of parity $p$ whose values differ by one across each edge. At weights $a=b=c=1$, fixing an admissible boundary height $\zeta$ gives the uniform law on its extensions. Sample $h_1,h_2$ independently with this common boundary. Define
\[
  D=\frac{h_2-h_1}{2},\qquad S=\frac{h_2+h_1}{2},\qquad
  \sigma=D\bmod 2,\qquad \tau=(p+\sigma)\bmod 2.
\]
Thus $\sigma(x)=0$ means that the two heights agree modulo four at $x$.

For a binary field $s$, form $G(s)$ by contracting each connected component of a level set of $s$ to a vertex. Discard internal edges and keep one edge for each pair of adjacent components. For boundary data $g$, write $\Hom(G(s);g)$ for the integer height functions with unit steps on this graph, pinned to $g(x)$ on the class of every $x\in\bdy$. Inconsistent pins give the empty set. Define $\Hom(\Omega;g)$ analogously.

\begin{theorem}\label{thm:product}
Fix a possible value $s$ of $\sigma$, and set $t=(p+s)\bmod2$. Conditional on $\sigma=s$, the pair $(D,S)$ is uniform on
\begin{equation}\label{eq:product}
 \Hom(G(s);0)\ \times\ \Hom(G(t);\zeta),
\end{equation}
where both functions lift constantly on their contracted classes. The graphs are planar and bipartite. The probability of $s$ is the cardinality of \eqref{eq:product} divided by $|\Hom(\Omega;\zeta)|^2$. For checkerboard data $\zeta=p$, every binary $s$ vanishing on $\bdy$ occurs.
\end{theorem}

\begin{proof}
Across any edge, the increments of $h_1,h_2$ belong to $\{-1,1\}$. If they agree, $S$ takes a unit step and $D$ stays constant. If they differ, $D$ takes a unit step and $S$ stays constant. Thus $D$ moves exactly across edges where $\sigma$ changes. Since $p$ changes across every edge, $S$ moves exactly where $\tau$ changes. Both quotient graphs are planar minors, with their two colours given by $s$ and $t$.

Conversely, lift any $(d,z)$ in \eqref{eq:product}. On each original edge exactly one lift takes a unit step. Hence $z-d,z+d$ are admissible heights with the given boundary. Starting from the boundary propagates the specified parities along every path, including $d\bmod2=s$. The two maps are inverses. All ordered height pairs have equal weight, giving both the product law and its normalizing factor. For $\zeta=p$, the binary functions $d=s$, $z=t$ already supply a lift.
\end{proof}

For a single height, Duminil-Copin, Harel, Laslier, Raoufi and Ray give a component formula and positive association for its absolute value under adapted boundary data \cite[\S2.1, (2.1) and Proposition 2.2]{DHLRR}. We use the same component count on $G(\sigma)$. Lis gives a related conditional product for primal and dual Potts spins with disjoint interfaces. Given a bond configuration, the primal clusters receive independent colours and the dual spins have an independent Potts law \cite[Proposition 1.2]{Lis}. In \eqref{eq:product} both factors are integer heights, and the conditioning field is determined by the two replicas on the same lattice.

\section{Positive association before and after averaging}

\begin{proposition}\label{prop:fkg}
Conditional on any attainable $\sigma=s$, the field $|D|$ is positively associated in the pointwise order. Under the checkerboard law on $\{0,1,2,3\}^2$, let $u,v$ be adjacent interior sites and $X_x=\mathbf 1_{\{|D(x)|>0\}}$. Then $X_x=\sigma(x)$ there and
\[
 \operatorname{Cov}(X_u,X_v)=-\frac{8}{2401}.
\]
\end{proposition}

\begin{proof}
On $G(s)$, a nonnegative height $f$ with zero pins has weight proportional to $2^{k(f)}$ under the law of $|D|$, where $k(f)$ counts the components of $\{f>0\}$. Each such component may be given either sign, independently. The support is closed under pointwise minimum and maximum, because these operations preserve pins, parities and the unit Lipschitz bound.

Call the vertices of colour $s=1$ odd. They have odd height and hence are all positive. Unless the quotient is a singleton, each even vertex has an odd neighbour. To count $k(f)$, start with one class for each odd vertex. For every positive even vertex, join all classes of its odd neighbours. The component count is the final number of classes. A join that meets $j$ classes changes the count by $1-j$. As more joins are included, $j$ can only decrease. This proves supermodularity in the set of positive even vertices. Meet and join of heights correspond to intersection and union of these sets. Consequently the weights satisfy the FKG lattice inequality, and the FKG theorem gives positive association. A singleton quotient carries the deterministic height zero.

For the checkerboard box there are four free sites. A height can differ from $p$ only by rising from $0$ to $2$ at an even site or falling from $1$ to $-1$ at an odd site. Adjacent defects are forbidden, and any other choice is admissible. The seven heights correspond to the independent sets of a four-cycle, with defects shown as filled dots below.
\begin{center}
\setlength{\unitlength}{1pt}
\squarepattern{}\qquad
\squarepattern{\defect{0}{0}}\quad
\squarepattern{\defect{16}{0}}\quad
\squarepattern{\defect{0}{16}}\quad
\squarepattern{\defect{16}{16}}\qquad
\squarepattern{\defect{0}{0}\defect{16}{16}}\quad
\squarepattern{\defect{16}{0}\defect{0}{16}}
\end{center}
For adjacent $u,v$, two sets have a defect at $u$, two at $v$, and three at neither. Disagreement at a site means exactly one replica has a defect there. Among the $49$ ordered pairs, $2\cdot2\cdot5=20$ disagree at $u$, and $2\cdot2\cdot2=8$ disagree at both sites. Hence the covariance is $8/49-(20/49)^2$.
\end{proof}

In this box $\sigma$ already determines $|D|$, so the negative covariance comes entirely from the parity law. The signed field $D$ itself is positively associated for every admissible common boundary. Indeed $h_2$ and $-h_1$ are independent positively associated heights by \cite[Proposition 2.1]{DHLRR}, and $D$ is increasing in their product order.

\newpage
\section{What the separating circuit determines}

\begin{proposition}\label{prop:markov}
Under one fixed checkerboard perimeter, there are two exterior configurations of $D$ agreeing on the entire circuit around the origin and inducing different probabilities of $D(0)>0$. In particular the marginal field $D$ need not be a nearest-neighbour spatial Markov field.
\end{proposition}

\begin{proof}
Use $\Omega=[-3,3]^2\cap\Z^2$ and let $Q_j=\{x:\|x\|_\infty=j\}$. Prescribe $D$ at every site except the origin. In $E_0$ prescribe zero throughout. In $E_1$ prescribe one on the even sites of $Q_2$ and zero elsewhere. Both prescriptions fix $D=0$ everywhere on $Q_1$. To realize $E_1$, start both heights at $p$ and raise $h_2$ by two on the prescribed even sites.

On $E_1$, $D$ changes along every edge of $Q_2$ and along the four edges from its axis intercepts toward the origin. Hence $S$ is constant along all these edges. The four neighbours of the origin have one common height in both copies. Given both exterior heights, each central height then takes either adjacent value with equal probability, independently of the other copy. Thus $\Pp(D(0)>0\mid E_1)=1/4$.

On $E_0$ the exterior heights agree between copies. If the four neighbour heights coincide, the same conditional probability is $1/4$. Otherwise the admissible central value is unique and the probability is zero. To realize this second case, change just one neighbour of the origin from $1$ to $-1$ in both checkerboards. Averaging over the common exterior gives $\Pp(D(0)>0\mid E_0)<1/4$.
\end{proof}

Ordering boundary differences can also reverse the desired comparison. Pin the corners of $[-1,1]^2\cap\Z^2$ to zero. With all midpoints $1$ in both traces, each centre draws independently from $\{0,2\}$, so $\Pp(D(0)>0)=1/4$. Change the traces at the midpoints to $(1,-1,-1,1)$ and $(1,1,-1,1)$ in cyclic order. The boundary half-difference increases at one site and stays fixed elsewhere, yet each centre is forced to zero. Fixing one trace still permits signed comparison in the other \cite[Proposition 2.1]{DHLRR}.

\section{A conditional arm and a cut bound}

In a rectangle with checkerboard perimeter and floor $y=0$, fix $x_0=(0,d)$ with $d$ a positive multiple of eight. Let $K_t$ and $R_t$ be the sites in $\Omega$ at $\ell^\infty$ distance at most $t$ and exactly $t$ from $x_0$, respectively. Fix an integer $r\ge2d$, with the top and sides more than $2r$ from $x_0$. Let $A(t)$ be the event that a path in $\{D>0\}$ joins $K_{d/8}$ to $R_t$ by nearest-neighbour or unit diagonal steps. Stop each witness on first arrival.

Let $C$ be the horizontal segment of lattice sites from $x_0$ to $x_0+(2r,0)$. Take $\sigma=1$ on $C$ and zero elsewhere. This parity has positive probability by Theorem~\ref{thm:product}. Its quotient has two vertices, the pinned complement and the segment, so $D$ is zero off $C$ and a single fair sign on $C$. Arrival at $R_r$ fixes that sign, giving
\begin{equation}\label{eq:corridor}
  \Pp(A(2r)\mid \sigma=\mathbf 1_C,\,A(r))=1.
\end{equation}
The choice $S=(p+\mathbf1_C)\bmod2$ realizes either sign with both heights in $[-1,2]$. This prescribes the parity inside the annulus as well as outside it.

A single exterior value also suffices at a height growing with scale. Put $N=d+2r+1$ and $v=(0,N)$ in $[-N-2,N+2]\times[0,2N+2]$. On $D(v)=N$, the Lipschitz bound and $D(0,0)=0$ force $D(0,y)=y$ for $0\le y\le N$, giving a vertical arm to $R_{2r}$. This event has positive probability. With $\ell(x)=\|x-v\|_1$, a realizing pair is
\[
  h_1(x)=\min\{p(x),-N+\ell(x)\},\qquad
  h_2(x)=\max\{p(x),N-\ell(x)\}.
\]
Each field has parity $p$, is unit Lipschitz, and equals $p$ on the perimeter. Along the floor $\ell(x)=N+|x_1|$, and on the other sides $\ell(x)\ge N+2$.

\newpage
\subsection*{Averaging over component signs}
Retain the pointwise unordered pair
$U=(h_1\wedge h_2,h_1\vee h_2)$, which determines $S$ and $|D|$. A \emph{cut} is a simple nearest-neighbour path in the closed half-annulus $K_{2r}\setminus K_{r-1}$, joining the floor to itself and separating $K_{d/8}$ from $R_{2r}$. Separation means that, together with the floor, the cut separates the two sets in the planar rectangle. All nonzero components below are global nearest-neighbour components of $\{|D|>0\}$.

\begin{proposition}\label{prop:cut}
Among cuts for which every nonzero component meeting the cut is disjoint from $K_r$, let $M(U)$ be the minimum number of distinct nonzero components met. Set $M=\infty$ if there is no such cut. Whenever $\Pp(A(r))>0$,
\begin{equation}\label{eq:cut}
 \Pp(A(2r)\mid A(r))\ \le\ 1-\Ee[2^{-M(U)}\mid A(r)],
 \qquad 2^{-\infty}=0.
\end{equation}
\end{proposition}

\begin{proof}
Given $U$, the nonzero components have independent fair signs. Indeed $D$ cannot cross from positive to negative in one step. Interchanging the two heights on one component preserves every edge condition, since the heights coincide at any neighbouring vertex outside it. The signs parameterize all ordered pairs above $U$, each with equal weight.

For finite $M$ choose a minimizing cut from $U$ alone, using a fixed order to break ties. Every first-arrival path to $R_r$ stays in $K_r$. Thus $A(r)$ is determined by signs other than the $M$ signs met by the cut. With probability $2^{-M}$ these are all negative, independently of arrival given $U$. Then $D\le0$ along the cut and $D=0$ on the floor. A lattice diagonal can meet a nearest-neighbour edge only at an endpoint, so no positive path can cross. We have proved
$\Pp(A(r)\setminus A(2r)\mid U)\ge 2^{-M}\Pp(A(r)\mid U)$, which also holds for infinite $M$. Integrating gives \eqref{eq:cut}.
\end{proof}

A cut of zero parity connected along its edges to the floor has $D=0$ throughout and gives $M=0$. More generally, a scale-uniform lower bound $\Pp(M\le m\mid A(r))\ge b>0$ at fixed $m$ would yield a factor $1-b2^{-m}$ at each dyadic scale. The corridor in \eqref{eq:corridor} has $M=\infty$ because every cut meets the component already carrying the arm. Single-height estimates in \cite[Lemma 4.7 and Proposition 9.3]{ADHLM} concern interior events for the height modulo four and boundary circuits for its percolation representation, respectively. The scale-uniform blocking probability conditional on arrival for two independent heights remains open here.

\section{Three-colour counts for the overlap parity}\label{sec:colours}

Assume for the rest of the note that $\zeta=p$. Let $C_3(G;g)$ count proper colourings by $\Z/3\Z$ with the colours at the pinned vertices fixed to $g\bmod3$. Write $Z=|\Hom(\Omega;p)|$.

\begin{theorem}\label{thm:colour}
For each binary $s$ vanishing on the perimeter, set $t=(p+s)\bmod2$. Then
\begin{equation}\label{eq:colour}
 \Pp(\sigma=s)=\frac{C_3(G(s);0)\,C_3(G(t);p)}{Z^2}.
\end{equation}
The first factor equals $P_{G(s)}(3)/3$, where $P_G$ is the chromatic polynomial.
\end{theorem}

\begin{proof}
Reduce the heights in \eqref{eq:product} modulo three. Conversely, pull a pair of quotient colourings back to $\Omega$. Lift each oriented coordinate difference to its representative in $\{-1,0,1\}$. The first coordinate changes exactly when $s$ changes, the second exactly when $t$ changes. Each changes an even number of times around a unit square. Its circulation is even, divisible by three, and of absolute value at most four, hence zero.

Since elementary squares generate the cycles of the filled rectangle, integrating from a perimeter vertex gives unique integer lifts once their initial values $(0,p)$ are fixed. The perimeter differences lift to the prescribed steps, so all pins agree. This inverts reduction modulo three on \eqref{eq:product}, giving \eqref{eq:colour}. The perimeter belongs to one $s$-class, whose three possible colours are equinumerous by symmetry.
\end{proof}

Equivalently, $(D,S)\bmod3$ is a homomorphism to $K_3\square K_3$ with the inherited pins. Conversely each edge of this product changes one coordinate, so $S-D,S+D$ are proper colourings and lift by the same plaquette argument. Counting changes of the $D$ coordinate along a path from the perimeter recovers $\sigma$ modulo two.

\section{Bond and site inequalities under checkerboard pins}\label{sec:bonds}

\begin{proposition}\label{prop:bonds}
Declare an edge active when $\sigma$ changes across it. Under the unconditioned law, the activation bonds fail positive association exactly on rectangular vertex boxes containing a $4\times3$ box, up to rotation.
\end{proposition}

\begin{proof}
Use a plaquette with its bottom edge on the floor and its two top vertices $u,v$ free. Its two vertical bonds and its top bond have indicators
$(\sigma(u),\sigma(v),\mathbf 1_{\{\sigma(u)\ne\sigma(v)\}})$.
Let $E$ require both vertical bonds active and $F$ require the top bond active. These increasing events are disjoint, each with positive probability by full support of $\sigma$, so their covariance is $-\Pp(E)\Pp(F)<0$. With at most two vertices in either dimension all sites are pinned. In the remaining $3\times3$ box the four bonds at the sole free site equal its parity and all others vanish. Increasing functions of a single Bernoulli variable have nonnegative covariance.
\end{proof}

\begin{proposition}\label{prop:sites}
In every checkerboard rectangle of even vertex dimensions at least $8$ horizontally and $4$ vertically, the full site lattice FKG condition fails for each of $\sigma$ and $|D|$. The witness is a negative conditional covariance at two neighbouring sites above the floor.
\end{proposition}

\begin{proof}
Write the rectangle as $[0,W]\times[0,H]$ on lattice sites, so $W,H$ are odd. Place a $4\times4$ vertex box $B=[L,R]\times[0,3]$ on the floor with $0<L<R<W$, $L$ even and $R=L+3$ (for example $L=2$). Fix $\sigma=s$ off the four interior sites of $B$. Take $s=0$ on the physical perimeter. At all other prescribed sites set
\[
 s(x,y)=
 \begin{cases}
  (y-3)\bmod2,& y\ge3,\\
  (L-x)\bmod2,& y=1,2,\;\; x\le L,\\
  (x-R)\bmod2,& y=1,2,\;\; x\ge R .
 \end{cases}
\]
This event has positive mass by Theorem~\ref{thm:product}. The perimeter of $B$ has $s=0$ and meets the floor, hence $D=0$ there. Above $B$, the field $t=(p+s)\bmod2$ is constant along each column to the physical top. On rows $1,2$ it is constant from each side of $B$ to the adjacent physical side. Thus $S$ inherits the corresponding pins. The distances $H-3,L,W-R$ are even, so $S=p$ on the frame.

Every compatible replica exterior therefore induces the same checkerboard product law inside $B$. Averaging gives this law under the stated $\sigma$ pins. The exterior pins $|D|=s$ give a subevent of positive mass, witnessed by $D=s,S=t$, and hence the same interior law. Proposition~\ref{prop:fkg} gives conditional covariance $-8/2401$ for the adjacent disagreement indicators in either case. Pinning coordinates preserves log-supermodularity. By FKG it would imply nonnegative covariance for these increasing site indicators, a contradiction.
\end{proof}

\subsection*{Unconditioned covariances in even squares}

In the square $\{0,\ldots,n-1\}^2$ with $n$ even, take the two middle sites in row $y=1$. Call the one above floor height $0$ site $u$ and the other $v$. Write $a_n=\Pp(h(u)=1)$ for a single copy. The only other height at $u$ is $-1$; at $v$ the choices are $0,2$. Reflection about the vertical midline followed by $h\mapsto 1-h$ gives $\Pp(h(v)=2)=1-a_n$. The defects $h(u)=-1$ and $h(v)=2$ cannot coexist. Each site has replica disagreement probability $2a_n(1-a_n)$, and both disagree precisely when the two replicas have opposite defects, with probability $2(1-a_n)^2$. Therefore
\begin{equation}\label{eq:cov}
 \operatorname{Cov}(\sigma(u),\sigma(v))=2(1-a_n)^2(1-2a_n^2).
\end{equation}

Write $H_n$ for the number of heights with $h(u)=1$ and $Z_n$ for the total. The ratios below use the raw counts. In each row $2H_n^2>Z_n^2$, so \eqref{eq:cov} gives a strictly negative unconditioned covariance.
\begin{center}
\footnotesize
\begin{tabular}{@{}r@{\qquad}c@{\qquad}r@{}}
$n$ & Exact $a_n=H_n/Z_n$ & Covariance (rounded) \\[2pt] \hline
4 & $\dfrac{5}{7}$ & $-0.003331945$\\\noalign{\vskip4pt}
6 & $\dfrac{993}{1322}$ & $-0.015905448$\\\noalign{\vskip4pt}
8 & $\dfrac{5492033}{7474305}$ & $-0.011229770$\\\noalign{\vskip4pt}
10 & $\dfrac{963440743480}{1305583070738}$ & $-0.012239166$\\\noalign{\vskip4pt}
12 & $\dfrac{5230697545449891584}{7111657020627320662}$ & $-0.011465730$\\\noalign{\vskip4pt}
14 & $\dfrac{892629297111668316016012022}{1213039653244899907872180826}$ & $-0.011579518$\\\noalign{\vskip4pt}
16 & $\dfrac{4774313188928540180074700005296754297}{6494209210696211480439308528411663853}$ & $-0.011353084$\\\noalign{\vskip4pt}
18 & $\dfrac{803452990668656752102705731117070124225106210677}{1092829001103470428650265862752651675963745966742}$ & $-0.011366151$
\end{tabular}
\end{center}

To reproduce the counts, reduce a single height modulo three and lift it as in Theorem~\ref{thm:colour}. Starting with the pinned top row, expose free sites one at a time, working downward and from left to right in each row. Store the most recently exposed colour in each free column. At the next site try each colour differing from its upper and left neighbours and from any adjacent right or bottom pin. Replace its column colour and sum the multiplicities of identical resulting states. At the end, $Z_n$ is the total multiplicity and $H_n$ the total with colour $1$ at $u$, since $-1$ has residue $2$. The accompanying standard-library verifier checks all eight count pairs and outputs the covariances as rational numbers.

The conditional lattice obstruction of Proposition~\ref{prop:sites} holds on arbitrarily large boxes. The sign of the unconditioned site covariance beyond the tested sizes, its half-plane counterpart, and the arrival-conditioned estimate in \eqref{eq:cut} remain open here.

\end{document}